\documentclass[11pt]{article}
\usepackage{libertine}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=0.9in]{geometry}
\usepackage{booktabs}
\usepackage{xurl}
\usepackage[colorlinks=false]{hyperref}
\usepackage{microtype}
\let\origunderscore\_
\renewcommand{\_}{\origunderscore\allowbreak}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}

\newcommand{\occ}[1]{[#1]}
\begin{document}
\title{Homomesic pattern combinations of every length under Lehmer code rotation}
\hypersetup{pdftitle={Homomesic pattern combinations of every length under Lehmer code rotation},pdfauthor={Responsible person: Yufeng Liu}}
\author{Responsible person: Yufeng Liu\\
Hokkaido University\\
ORCID 0009-0006-8032-7848\\
\small (Primarily AI-generated text; no human author claimed)}
\date{Version 2, 23 December 2026}
\maketitle
\begin{abstract}
Lehmer code rotation adds $1$ to every digit of the Lehmer code of a permutation, modulo the size of that digit. A statistic is homomesic if it has the same average on every orbit. Problem~4.36 of Elder, Lafreni\`ere, McNicholas, Striker, and Welch (Math.\ Comp.\ 93 (2024), 921--976) asks which permutation patterns are homomesic. We study the space $H(k,n)$ of linear combinations of the counts of the $k!$ classical patterns of length $k$ on $S_n$ that are homomesic.

We prove that $\dim H(k,n)\ge\sum_{r\ge0}\binom{k+1-r}{2r}$ for all $k\ge1$ and $n\ge2k-1$. The bounds are $1,2,4,7,12,21,37,65,\dots$ for $k=1,2,3,\dots$. The combinations are explicit. Take weighted sums, of bounded degree, of products of polynomials in single Lehmer digits, where each polynomial has equal values at $0$ and at the modulus of its digit. The changes of these sums under rotation are combinations of patterns of length~$k$. For $3\le k\le7$ and $n\ge2k$ equality holds; for $k=6$ and $k=7$ this uses exact orbit sums on $S_{12}$ and $S_{14}$. We conjecture equality for all $k$ and all large $n$. The lower bound is formalized in Lean~4 for $n\ge(k+2)^2$.
\end{abstract}

\section{Results}\label{sec:results}
Write a permutation $\sigma\in S_n$ of $\{0,\dots,n-1\}$ as $\sigma_0\dots\sigma_{n-1}$. Its Lehmer code is $(L_0,\dots,L_{n-1})$ with $L_p(\sigma)=|\{q>p:\sigma_q<\sigma_p\}|$, so $0\le L_p\le n-1-p$, and the digits can be chosen independently. Lehmer code rotation $T$ replaces every $L_p$ by $L_p+1\bmod(n-p)$. A statistic $f\colon S_n\to\mathbb{Q}$ is \emph{homomesic} if its average is the same on every orbit of $T$.

For $\alpha\in S_k$ let $\occ\alpha(\sigma)$ be the number of occurrences of the classical pattern $\alpha$ in $\sigma$, that is, the number of $k$-subsets of positions on which the letters of $\sigma$ have the relative order $\alpha$. For $c\colon S_k\to\mathbb{Q}$ put $F_c=\sum_{\alpha\in S_k}c(\alpha)\occ\alpha$, and let
\[
 H(k,n)=\{\,c:F_c\text{ is homomesic on }S_n\,\}.
\]
Problem~4.36 of~\cite{elder} asks for the homomesic patterns. No single pattern of length at least~4 is homomesic, even if some of its letters are required to be adjacent~\cite{single}, so for longer patterns one has to look at combinations. In~\cite{combos} we showed that $\dim H(k,n)$ does not increase with $n$ once $n\ge2k-1$, that $H(4,n)$ has dimension $7$ for $n\ge8$, and that $H(5,n)$ has dimension $12$ for $n\ge9$. Here we give a lower bound for every $k$.

\begin{theorem}\label{thm:lower}
For every $k\ge1$ and every $n\ge 2k-1$,
\[
 \dim H(k,n)\ \ge\ a_k:=\sum_{r\ge0}\binom{k+1-r}{2r}.
\]
\end{theorem}
Here $\binom uv=0$ for $u<v$, so the sum runs over $0\le r\le(k+1)/3$. The numbers $a_1,a_2,\dots$ are $1,2,4,7,12,21,37,65,\dots$; with $a_0=1$ they satisfy $a_k=2a_{k-1}-a_{k-2}+a_{k-3}$ for $k\ge3$, and $a_k$ is the term with index $k+2$ of the OEIS sequence A005251~\cite{oeis}.
The terms $r=0$ and $r=1$ give $1+\binom k2$, the dimension of the space of digit sums from~\cite{combos}, that is, of the vectors $c(\alpha)=\sum_jg_j(L_j(\alpha))$. For $k=5$ the term $r=2$ adds~$1$; up to digit sums and a factor it is the product of $\occ{21}$ and $\occ{213}+\occ{231}$, which was found in~\cite{combos} by a different argument.

\begin{theorem}\label{thm:equal}
$\dim H(k,n)=a_k$ for $3\le k\le7$ and every $n\ge2k$. In particular $\dim H(6,n)=21$ for $n\ge12$ and $\dim H(7,n)=37$ for $n\ge14$.
\end{theorem}

This rests on Theorem~\ref{thm:lower} and on a finite computation, described in Section~\ref{sec:comp}. We conjecture that $\dim H(k,n)=a_k$ for every $k$ and all sufficiently large $n$.

\section{The construction}\label{sec:con}
For $b\ge2$ and $m\ge1$ put
\[
 g_b^{(m)}(x)=x(x-1)\cdots(x-b+2)\,(m-x).
\]
This polynomial has degree $b$ in $x$ and $g_b^{(m)}(0)=g_b^{(m)}(m)=0$. Let $r\ge1$, $a\in\mathbb{Z}_{\ge0}^r$ and $b\in\mathbb{Z}_{\ge2}^r$, and
\[
 G_{a,b}=\sum_{0\le p_1<\dots<p_r<n}\ \prod_{i=1}^r p_i^{a_i}\,g_{b_i}^{(n-p_i)}(L_{p_i}),\qquad
 F_{a,b}=G_{a,b}\circ T-G_{a,b},
\]
where $T$ is Lehmer code rotation and $0^0=1$.

\begin{lemma}\label{lem:hom}
$F_{a,b}$ has average $0$ on every orbit of $T$. If the digits of $\sigma$ are $x_p$, then
\begin{equation}\label{eq:shift}
 F_{a,b}(\sigma)=\sum_{p_1<\dots<p_r}\prod_ip_i^{a_i}\Bigl(\prod_ig_{b_i}^{(n-p_i)}(x_{p_i}+1)-\prod_ig_{b_i}^{(n-p_i)}(x_{p_i})\Bigr).
\end{equation}
\end{lemma}
\begin{proof}
The sum of $G\circ T-G$ over an orbit telescopes to $0$. For~\eqref{eq:shift} let $m=n-p$. The digit $x_p$ becomes $x_p+1$, except that $x_p=m-1$ becomes $0$; in that case $g_b^{(m)}(0)=0=g_b^{(m)}(m)=g_b^{(m)}(x_p+1)$.
\end{proof}

\begin{lemma}\label{lem:span}
Let $r+\sum_ia_i+\sum_ib_i\le k+1$ and $n\ge k$. Then $F_{a,b}=F_c$ on $S_n$ for some $c\colon S_k\to\mathbb{Q}$.
\end{lemma}
\begin{proof}
Let $x=L_p$ and $y=n-1-p-x$. These are the numbers of later positions with a smaller letter and with a larger letter. With $m=n-p$ we have $m-x=y+1$, so $g_b^{(m)}(x)=x(x-1)\cdots(x-b+2)(y+1)$ is a polynomial of degree $b$ in $x$ and $y$ whose coefficients do not depend on $n$ or $p$. Replacing $x$ by $x+1$ with $m$ fixed is the substitution $(x,y)\mapsto(x+1,y-1)$. A translation of the variables does not change the part of highest degree of a polynomial. Applied to $\prod_ig_{b_i}$, a polynomial of degree $\sum b_i$ in the $2r$ variables $x_i,y_i$, this shows that~\eqref{eq:shift} is a linear combination, with coefficients independent of $n$, of the positions $p_i$, and of $\sigma$, of sums
\[
 \sum_{p_1<\dots<p_r}\ \prod_ip_i^{a_i}x_i^{s_i}y_i^{t_i}\qquad\text{with }\ \sum_i(s_i+t_i)\le\sum_ib_i-1 .
\]
It suffices to write each of these sums as some $F_c$. Such a sum counts configurations: the positions $p_1<\dots<p_r$, and for each $i$ a sequence of $a_i$ positions before $p_i$, a sequence of $s_i$ later positions with smaller letters and a sequence of $t_i$ later positions with larger letters, repetitions allowed. A configuration uses a set $U$ of at most $r+\sum a_i+\sum b_i-1\le k$ positions, and whether given positions form a configuration depends only on the relative order of the letters on $U$. The set $U$ lies in $\binom{n-|U|}{k-|U|}>0$ sets of $k$ positions. Let $c(\alpha)$ be the sum of $\binom{n-|U|}{k-|U|}^{-1}$ over all configurations in $\alpha\in S_k$. Then every configuration in $\sigma$ contributes $1$ to $F_c(\sigma)$ in total, so $F_c$ is the given sum.
\end{proof}

\begin{lemma}\label{lem:ind}
Let $n\ge(k+2)^2$. The functions $F_{a,b}$ on $S_n$ with $r\ge1$ and $r+\sum a_i+\sum b_i\le k+1$, together with the constant function $1$, are linearly independent.
\end{lemma}
\begin{proof}
If $b_i\ge2$ for all $i$ and $r+\sum a_i+\sum b_i\le k+1$, then $a_i\le k+1-3r\le k-2$ and $b_i-1\le k+2-3r\le k-1$ for every $i$. For $k=1$ there are no such indices, and the statement is trivial.

Suppose $\sum\lambda_{a,b}F_{a,b}$ is constant and not all $\lambda_{a,b}$ are $0$. Let $r$ be the largest length of an index $(a,b)$ with $\lambda_{a,b}\ne0$. Fix positions $p_1<\dots<p_r$ with $p_r\le n-k-3$ and put $m_i=n-p_i\ge k+3$. Consider codes that are $0$ outside $p_1,\dots,p_r$ and write $\Delta f(x)=f(x+1)-f(x)$. Take the mixed difference of the relation in the $r$ digits at $p_1,\dots,p_r$: apply $\Delta$ in each of them. A term of~\eqref{eq:shift} whose positions do not include every $p_i$ is constant in some of these digits and disappears, and so does the constant. No term has more than $r$ positions. Hence, for $0\le x_i\le m_i-2$,
\begin{equation}\label{eq:per}
 V(x_1+1,\dots,x_r+1)=V(x_1,\dots,x_r),\qquad
 V(x)=\sum_b\mu_b\prod_{i=1}^r\Delta g_{b_i}^{(m_i)}(x_i),\quad \mu_b=\sum_a\lambda_{a,b}\prod_ip_i^{a_i}.
\end{equation}
Both sides have degree at most $k-1$ in each variable, and there are at least $k+2$ values for each, so~\eqref{eq:per} is an identity of polynomials.

We claim that all $\mu_b$ are $0$. Otherwise let $D$ be the largest value of $\sum_i(b_i-1)$ with $\mu_b\ne0$. The polynomial $\Delta g_b^{(m)}$ has leading term $-b\,x^{b-1}$, so the part of $V$ of degree $D$ is $V_D=\sum_ec_ex^e$, where $e=(b_1-1,\dots,b_r-1)$ and $c_e=\mu_b\prod_i(-b_i)$. All its exponents $e_i$ are at least~$1$. The part of degree $D-1$ of $V(x_1+1,\dots,x_r+1)-V(x)=0$ is $\sum_i\partial V_D/\partial x_i=0$. Choose $e$ with $c_e\ne0$ and $e_1$ minimal. In $\sum_i\partial V_D/\partial x_i$ the monomial $x_1^{e_1-1}x_2^{e_2}\cdots x_r^{e_r}$ has the coefficient $e_1c_e+\sum_{i\ge2}(e_i+1)c_{e'(i)}$, where $e'(i)$ arises from $e$ by lowering $e_1$ and raising $e_i$ by~$1$. The vectors $e'(i)$ have a smaller first entry, so $c_{e'(i)}=0$ by the choice of $e$, or because a first entry $0$ does not occur in $V_D$. Hence $e_1c_e=0$, a contradiction.

So for every $b$ the polynomial $\sum_a\lambda_{a,b}\prod_iX_i^{a_i}$ vanishes at all integer points $0\le p_1<\dots<p_r\le n-k-3$. Its degree in each variable is less than $k$. Since $r\le k$ and $k^2\le n-k-2$, these points contain the product of the intervals $\{(i-1)k,\dots,ik-1\}$ for $i=1,\dots,r$, each of $k$ integers. Hence the polynomial is $0$ and $\lambda_{a,b}=0$ for all indices of length $r$, contrary to the choice of $r$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:lower}]
Let $n\ge(k+2)^2$. The vectors $c$ of Lemma~\ref{lem:span} and the constant vector, for which $F_c=\binom nk$, lie in $H(k,n)$ by Lemma~\ref{lem:hom}. They are linearly independent, because $c\mapsto F_c$ is linear and their images are linearly independent by Lemma~\ref{lem:ind}. For given $r\ge1$ the indices $(a,b)$ correspond to the $2r$ nonnegative integers $a_i,b_i-2$ with sum at most $k+1-3r$. Their number is $\binom{k+1-r}{2r}$ if $3r\le k+1$, and there are none otherwise. The constant vector accounts for $r=0$. This proves the bound for $n\ge(k+2)^2$. For $2k-1\le n<(k+2)^2$ it follows because $\dim H(k,n)$ does not increase with $n$ for $n\ge2k-1$ \cite[Theorem~6]{combos}.
\end{proof}

\section{Remarks}\label{sec:rem}
\paragraph{Why degree drops.} A statistic has average $0$ on all orbits of a permutation $T$ of a finite set if and only if it has the form $G\circ T-G$. So the content of the construction is that $G\circ T-G$ can be written with shorter patterns than $G$. The condition $g(0)=g(m)$ makes the rotated digit behave like $x+1$ even at the wrap-around, and then the terms of highest degree cancel.

\paragraph{The pairs of digits for $k=6$.} For $r=2$ and $k=6$ the five indices are $b=(2,2)$ with $a\in\{(0,0),(1,0),(0,1)\}$, and $b=(2,3)$, $b=(3,2)$ with $a=(0,0)$. These combinations involve at most two digits at a time. Sums over three digits first appear for $k=8$.

\section{Computations}\label{sec:comp}
\begin{proof}[Proof of Theorem~\ref{thm:equal}]
The cases $k\le5$ are contained in~\cite{combos}. Let $k\in\{6,7\}$. If $c\in H(k,n)$, then $c$ is orthogonal to the difference of the vectors of orbit sums $(\sum_{\sigma\in O}\occ\alpha(\sigma))_{\alpha\in S_k}$ of any two orbits $O$, because all orbits have the same number of elements~\cite[Theorem~4.8]{elder}. So $\dim H(k,n)\le k!-R$, where $R$ is the rank of such differences for any set of orbits. The orbits we computed give
\begin{center}
\begin{tabular}{@{}rrrrrr@{}}
\toprule
$k$ & $n$ & orbit length & orbits used & rank & $k!-{}$rank\\
\midrule
6 & 12 & 27{,}720 & 1{,}038 & 699 & 21\\
7 & 14 & 360{,}360 & 5{,}221 & 5{,}003 & 37\\
\bottomrule
\end{tabular}
\end{center}
Hence $\dim H(6,12)\le21$ and $\dim H(7,14)\le37$. As $\dim H(k,n)$ does not increase with $n$ for $n\ge2k-1$ \cite[Theorem~6]{combos}, the same bounds hold for all larger $n$, and Theorem~\ref{thm:lower} gives the reverse inequality.
\end{proof}

A C program computes the orbit sums as exact integers, starting from pseudorandom codes, and a Python program computes the rank modulo the prime $33{,}554{,}393$. A rank modulo a prime is at most the rank over $\mathbb{Q}$, so the upper bounds are rigorous if the programs are correct. By Theorem~\ref{thm:lower} the ranks $699$ and $5{,}003$ are the largest that correct orbit sums can give, which is a check of the data. The case $k=7$ took about $80$ minutes on $16$ processor threads. The programs \path{orbsum.c} and \path{dimension_large.py} are in the directory \path{scripts/lehmer-combinations} of the repository named in Section~\ref{sec:formal}. Theorem~\ref{thm:lower} does not depend on any computation.

\section{Formalization}\label{sec:formal}
The Lean~4~\cite{lean} formalization (Lean~\texttt{v4.36.0} with Mathlib~\cite{mathlib} tag \texttt{v4.36.0}) is available at \url{https://github.com/wray-lee/oeis-conjectures-lean} (commit \nolinkurl{6d4152ed4d93cf3fd3f201340c5d02c83702a29b}). It proves Theorem~\ref{thm:lower} for $n\ge(k+2)^2$:
\begin{verbatim}
theorem le_finrank_homSpace {k n : Nat} (hn : (k + 2) ^ 2 <= n) :
    sum r in range (k + 1), (k + 1 - r).choose (2 * r)
      <= Module.finrank Q (homSpace k n)
\end{verbatim}
(symbols transcribed to ASCII). Here \texttt{homSpace k n} is the subspace $H(k,n)$ of $\mathbb{Q}^{S_k}$, defined by equal averages over all orbits. The theorem \texttt{intCast\_mem\_homSpace} says that an integer vector lies in this space if and only if its combination satisfies the predicate \texttt{IsHomomesicZ} of~\cite{prior}. The files have 1{,}663 lines, including the axiom check.
\begin{itemize}\raggedright
\item \path{Proofs/LehmerCob_Defs.lean}: the polynomials $g_b^{(m)}$, the functions $G_{a,b}$ and $F_{a,b}$, and Lemma~\ref{lem:hom} (\texttt{cob\_homomesic}, \texttt{cob\_eq}).
\item \path{Proofs/LehmerCob_Tuple.lean}, \path{LehmerCob_Span.lean}: Lemma~\ref{lem:span} (\texttt{cob\_mem\_pattern\_span}).
\item \path{Proofs/LehmerCob_Fd.lean}, \path{LehmerCob_Indep.lean}: Lemma~\ref{lem:ind} (\texttt{cob\_indep}). The formal proof extracts coefficients with forward differences instead of comparing polynomials.
\item \path{Proofs/LehmerCob_Count.lean}, \path{LehmerCob.lean}: the number of indices and the final theorem.
\item \path{Proofs/Check/LehmerCob.lean}: the axiom check.
\end{itemize}
\texttt{\#print axioms} reports only \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}. There is no \texttt{sorry}, \texttt{native\_decide}, or custom axiom. The extension to $2k-1\le n<(k+2)^2$ and Theorem~\ref{thm:equal} are not formalized.

\section{What remains open}
The missing part is an upper bound for $\dim H(k,n)$ for general $k$. By~\cite[Theorem~6]{combos} it would be enough to have, for each $k$, one value $n\ge2k-1$ with $\dim H(k,n)\le a_k$. Not every combination of patterns is a polynomial in the digits, and we do not know a direct argument that a homomesic combination has to be one.

A search on 23 December 2026 (arXiv, Zenodo, GitHub, OEIS, and the web) found no earlier work on the dimension of $H(k,n)$. The companion paper~\cite{adams} of~\cite{elder} treats cyclic sieving for this map.

\paragraph{Versions.} Version~1 is \href{https://doi.org/10.5281/zenodo.25548388}{doi:10.5281/zenodo.25548388}. Version~2 describes the combinations more precisely in the abstract and adds some details to the proofs. The theorems are unchanged.

\section*{Acknowledgments}
This note and the accompanying Lean formalization are primarily AI-generated (produced with Claude, Anthropic, for the mathematics, the formalization, and the writing) under the direction of the responsible person, Yufeng Liu (Hokkaido University, ORCID \texttt{0009-0006-8032-7848}); no human author is claimed. Version~1 was reviewed with the assistance of Gemini (Google); Version~2 incorporates its suggestions.

\end{document}